\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,tikz}
\definecolor{navy}{HTML}{20496A}
\definecolor{pine}{HTML}{006955}
\definecolor{clay}{HTML}{A54418}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=navy,
 bookmarksnumbered=true,pdftitle={A PTAS for Gapless Minimum Error Correction},
 pdfauthor={Shilpa Garg and Tobias M\"omke}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\E}{\mathbb E}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\newcommand{\gmec}{\textup{\textsc{Gapless MEC}}}

\allowdisplaybreaks[2]
\title{\vspace{-2.4em}A PTAS for Gapless Minimum Error Correction}
\author{Shilpa Garg\\[-.1em]\small The University of Manchester, UK
\and Tobias M\"omke\\[-.1em]\small University of Augsburg, Germany}
\date{\vspace{-1.6em}}

\begin{document}
\maketitle
\begin{abstract}
In Gapless Minimum Error Correction each row of a binary matrix is
observed on an interval of columns. We seek two strings of the same
length as the rows. Each row is assigned to one string, and we
minimize the total number of mismatches at observed entries.
Garg and M\"omke (ESA 2018) gave a quasi-polynomial time approximation
scheme for this problem. They also gave a polynomial-time approximation
scheme when no row interval strictly contains another.

We give a deterministic polynomial-time approximation scheme for
arbitrary row intervals. It works over any finite alphabet.

The main step takes a pair of cost $U$ and, for any fixed $\delta>0$,
finds a pair of cost at most $\OPT+\delta(\OPT+U)$, where $\OPT$
is the minimum cost. We repeat this step until the cost no longer
decreases. For binary data we first correct each row to the nearer
of the two current strings. To evaluate a new pair, we count how
many corrected bits favor each string at columns where the two
differ. A single recursive partition lets us approximate the smaller
count for rows of every length. We use interval counters to account
for changes in the preferred string when we restore the original
entries.
\end{abstract}

\section{Introduction}

In diploid haplotype assembly we are given DNA fragments from the
two copies of a chromosome. Each fragment tells us which variant,
or allele, it carries at several sites. We seek the two sequences
of alleles, called haplotypes, that best explain the fragments.
We do not know which copy a fragment comes from, but one copy
must account for all its observations~\cite{lippert}.

Write the fragments as rows of a matrix, with one column for each
site in chromosome order. For sites with two possible alleles we
use the symbols zero and one. Suppose that the observations in each
row are consecutive. We want to change as few observed entries as
possible so that we can partition the rows into two classes.
Within a class, any two rows must agree on their overlap.
This is \emph{Gapless Minimum Error Correction} (\gmec).

\paragraph{The problem.}
Let $n$ and $m$ denote the numbers of rows and columns, and write
$[m]=\{1,\ldots,m\}$. For a finite nonempty alphabet $\Sigma$,
row $i\in[n]$ gives a symbol $x_{ij}\in\Sigma$ at each
column $j$ of an interval $I_i=[l_i,r_i]\subseteq[m]$, including
both endpoints. Unobserved entries impose no conditions.
A class of agreeing rows extends to a string in $\Sigma^m$ by
filling in the unused positions arbitrarily. Conversely, for a
pair $C=(C^0,C^1)$ of strings we can correct each row to the closer
string, counting one change per mismatch. Thus we seek
\[
  \OPT=\min_{C^0,C^1\in\Sigma^m}\cost(C),\qquad
  \cost(C)=\sum_{i=1}^n\min_{b\in\{0,1\}}d_i(C^b),\qquad
  d_i(y)=\sum_{j\in I_i}\ind{x_{ij}\ne y_j},
\]
where $\ind{\cdot}$ denotes the indicator. We call $b$ the label
of the row. Empty rows have cost zero and may be discarded.
Only equality within columns matters, so we use integers in $[n]$
for the distinct symbols observed in each column.

\begin{theorem}\label{th:main}
For every $0<\eps\le1$, there is a deterministic algorithm for
\gmec{} on an $n\times m$ matrix over any finite alphabet that finds
two strings and an assignment of cost at most $(1+\eps)\OPT$ in time
$(nm)^{\poly(1/\eps)}$.
\end{theorem}

The alphabet size need not be fixed. A site may have more than
two possible alleles even though we seek just two haplotypes. For example, in the assembly graph
of Garg et al.~\cite[Problem~1]{bubbles}, alternative paths between
two vertices represent the alleles at one site. Our result covers
consecutive observations with unit substitution costs.

We can also prescribe a nonempty list $\mathcal A_j\subseteq\Sigma^2$
of allowed pairs $(C^0_j,C^1_j)$ at any column $j$. For instance,
if we know that the two copies carry different alleles at a binary
site, the allowed pairs are $01$ and $10$~\cite[Section~5]{wang}.
The same guarantee holds for the minimum over feasible pairs, with
additional time polynomial in the total length of the lists
(Section~\ref{sec:improve}). Section~\ref{sec:consequences} applies
the scheme to rank-one approximation and to Manhattan two-median
with interval observations.

\paragraph{Previous bound.}
For binary matrices, Garg and M\"omke~\cite[Theorems~1 and~2]{gm}
gave a polynomial-time approximation scheme (PTAS) when no row
interval strictly contains another, and a quasi-polynomial time
approximation scheme for arbitrary intervals. Their algorithm
groups the rows by length. A single column can belong to rows of
logarithmically many length classes. Keeping a polynomial number of
possibilities for each class and taking their product accounts for
the quasi-polynomial running time.

\subsection{How to improve a solution}

Consider binary matrices without restrictions on the pair. For a fixed assignment
we can find the best strings by taking a majority in each class at
each column. For fixed strings we can assign the rows independently.
The difficulty is to choose the strings and the assignment together.
An interval that begins early may change its preferred string at
the very last column.

Start with any pair $P=(P^0,P^1)$. Correct each row to the closer
of the two strings on its interval. The corrected matrix has a
particularly simple description. In addition to $P$ and the intervals
we need just one bit per row, telling us which string to use. We
will choose a new pair $C$, allowing every row to change its label.

\paragraph{Fitting the corrected rows.}
Where $C^0$ and $C^1$ agree, the cost is independent of the label.
Charge the errors of the original rows there and delete these columns
for the moment. The observations of each row are still consecutive.
Every remaining bit of a corrected row agrees with exactly one
candidate string. Regard it as a vote for that string. The cost of
the corrected row is the number $g$ of votes for the less popular
string.

Even a very long row may have just one minority vote. An additive
error proportional to its length can therefore be much too large.
The same observation helps us compute its cost. Any subset of more
than $2g$ votes has the same majority as the whole row. Once we have
seen such a subset, we need only count subsequent votes against its
majority. We need not know $g$ to use this rule.

Our first dynamic program divides the remaining columns into halves
recursively, using the same divisions for all rows. Starting with the largest blocks
contained in a row, we add successively smaller blocks at its ends.
Usually a nearby block already determines which majority to use.
The delicate case is a short row crossing the boundary between two
large blocks. Counting separately on the two sides could give cost
zero even if the two halves vote unanimously for opposite strings.
Section~\ref{sec:tree} shows how to charge for requiring one label
on both sides and how to shift the divisions so that the total
extra cost is small.

\paragraph{Restoring the original entries.}
The corrected rows alone cannot tell us how well $C$ fits the input.
Two rows can become identical after the same number of changes and
still prefer different strings of $C$ (Figure~\ref{fig:example}).
The positions of the changes matter.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.68cm,y=.52cm,font=\small]
\fill[navy!10] (0,-.43) rectangle (2,1.43);
\fill[pine!11] (2,-.43) rectangle (6,1.43);
\fill[clay!13] (0,-2.03) rectangle (2,-1.17);
\fill[clay!13] (2,-3.03) rectangle (4,-2.17);
\foreach \x/\a/\b/\c/\d in {0/1/0/1/0,1/1/0/1/0,2/0/1/0/1,3/0/1/0/1,4/0/1/0/0,5/0/1/0/0}{
  \node at (\x+.5,1) {$\a$}; \node at (\x+.5,0) {$\b$};
  \node at (\x+.5,-1.6) {$\c$}; \node at (\x+.5,-2.6) {$\d$};}
\foreach \y/\a in {1/C^0,0/C^1,-1.6/x_1,-2.6/x_2}
  \node[anchor=east] at (-.22,\y) {$\a$};
\draw[black!40] (-1.25,-.8)--(6.15,-.8);
\node at (8.7,1) {$d_i(C^0)$};
\node at (11.8,1) {$d_i(C^1)$};
\node at (15.25,1) {nearer string};
\foreach \x/\first/\second in {8.7/0/4,11.8/6/2,15.25/C^0/C^1}{
  \node at (\x,-1.6) {$\first$}; \node at (\x,-2.6) {$\second$};}
\draw[black!40] (7,-.8)--(17.2,-.8);
\end{tikzpicture}
\caption{For the current pair $P=(000000,111111)$, both rows are
corrected to $000000$. The shaded entries are the two changes in
each row. The corrected rows both prefer $C^0$. Restoring the two
changes reverses this preference for $x_2$ alone.}
\label{fig:example}
\end{figure}

If we changed $z$ entries in a row, restoring them changes the
distance to either string by at most $z$. Summed over the rows,
these bounds give exactly $\cost(P)$. This gives us a scale for an
additive error in the second calculation. Fitting the corrected rows
requires a relative bound, since their cost under $C$ may be large
even when $\cost(P)=0$.

A second dynamic program reads $C$ from left to right.
At each cut it estimates how many changes in a row favor each label,
including changes on the unread side of the cut. The estimates help
us choose a label. We credit a saving only when we encounter a
changed position at which the original entry agrees with the chosen
string. A row could collect too many savings if it switched labels.
The interval counters of M\"omke~\cite{framework} come with local
tests that detect such switches. We charge a penalty for each failed
test. Section~\ref{sec:graph} shows that the penalties cover any
excess savings and that there is a choice of counters for which
the total penalty is small.

\paragraph{Combining the two calculations.}
The first dynamic program chooses $C$ recursively. In each subproblem
we record where the second program enters and leaves the corresponding
interval. Both programs then evaluate the same pair. For a parameter
$0<\eta\le1/8$ their joint minimum gives a pair $C'$ satisfying
\[
  \cost(C')\le (1+2\eta)\OPT+3\eta\cost(P).
\]
Thus whenever $\cost(P)>(1+2\eta)\OPT/(1-3\eta)$ the next pair is
cheaper. We can start with an arbitrary pair and stop as soon as the
cost fails to decrease.

\subsection{The role of the interval assumption}

\paragraph{Complete rows.}
If every row is observed on all columns, the problem without
restrictions on the pair is Hamming two-median. For a fixed number
of centers, Ostrovsky and Rabani~\cite{or} gave approximation
schemes for the Hamming cube and for the $\ell_1$ metric.
For a fixed finite alphabet a deterministic PTAS for two centers
also follows from the algorithm of Jiao, Xu, and
Li~\cite[Theorem~4]{jxl} for two consensus patterns by setting the
pattern length to the full input length. For integer alphabets of
size polynomial in the number of strings, El Ghazi et
al.~\cite[Theorem~1.2]{elghazi} give a randomized streaming
algorithm for Hamming $k$-median that achieves ratio $1+\eps$
with high probability in time $2^{\poly(k,1/\eps)}nm\operatorname{polylog} n$.

For complete binary rows, the same optimal solutions maximize the
number of agreements in the hypercube segmentation problem of
Kleinberg, Papadimitriou, and Raghavan~\cite{kpr}. Alon and
Sudakov~\cite{as} gave a PTAS for this maximization problem.
Losing an $\eps$ fraction of the agreements may cost
$\Theta(\eps nm)$ extra errors even when $\OPT=1$.
As the number of agreements and the number of errors sum to $nm$,
the NP-hardness result of Feige~\cite[Theorem~1]{feige} for two
segments applies to both objectives. Taking $\eps=1/(nm+1)$
would recover the exact minimum, since the error count is integral.
Hence a fully polynomial-time approximation scheme for \gmec{}
would imply $\mathrm P=\mathrm{NP}$.

\paragraph{One gap per row.}
Cilibrasi, van Iersel, Kelk, and Tromp~\cite{cikt} proved NP-hardness
for gapless instances and APX-hardness when each row may have one
internal block of unobserved entries. Bonizzoni et al.~\cite[Section~3]{bon}
used a reduction from Edge Bipartization for unrestricted MEC in
which each \emph{column} has two observations. To obtain hardness
for one gap, we use two observations per \emph{row}.

Even with at most one gap per row it is NP-hard to approximate
MEC within any fixed factor greater than one. In \emph{Min-UnCut}
we color the vertices of a graph with two colors so as to minimize
the number of monochromatic edges. We use both orientations of each
edge in the construction of Cilibrasi et al.~\cite{cikt}.
Make one column per vertex and, for each edge $uv$, give two rows
observed only at $u,v$, with entries $01$ and $10$.
These rows have at most one gap each. A coloring and its
complement pay twice the number of monochromatic edges. Conversely, given $C$, color $v$ by $C^0_v$ when the two strings
differ there, and use an independent fair bit otherwise.
If both colors are prescribed, the two rows cost two for a monochromatic
edge and zero otherwise. On every other edge they cost at least one,
and the edge is monochromatic with probability $1/2$. Hence some
coloring has at most $\cost(C)/2$ monochromatic edges. The MEC
optimum is exactly twice the Min-UnCut optimum, and the claim follows
from the hardness theorem for Min-UnCut~\cite[Theorem~1.1]{uncut}.

\section{Improving a pair of strings}\label{sec:improve}

Our improvement step for binary matrices allows restrictions
on the output pair. We use this freedom to encode larger alphabets.
Read a binary
pair $C$ as a word of length $m$ with letters $(C^0_j,C^1_j)$.
A directed graph $\mathcal B$ has layers $0,\ldots,m$ and arcs from
layer $j-1$ to layer $j$ labeled by pairs of bits. Parallel arcs
are allowed. A pair is \emph{feasible} if its word labels a path
from a designated vertex in layer zero to a designated vertex in
layer $m$. We say that $\mathcal B$ accepts this word. We assume there is such a path and write $|\mathcal B|$ for
the number of vertices and arcs together. To impose just the lists
$\mathcal A_j$, take one vertex per layer and one arc per allowed
pair, using all four pairs at an unrestricted column.

\begin{proposition}\label{prop:improve}
Given a feasible binary pair $P$ and $0<\eta\le1/8$, we can find a
feasible pair $C'$ in deterministic time
$(nm)^{\poly(1/\eta)}\poly(|\mathcal B|)$ such that
\[
  \cost(C')\le (1+2\eta)\OPT+3\eta\cost(P),
\]
where $\OPT$ is the minimum over the words accepted by $\mathcal B$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:main} assuming Proposition~\ref{prop:improve}]
First consider binary data with the graph $\mathcal B$.
Find any accepting path and let $P$ be its pair of strings.
If no observations remain, return $P$.
Choose a reciprocal power of two $\eta$ with
$\eps/16<\eta\le\eps/8$.
Apply Proposition~\ref{prop:improve} and replace $P$ by $C'$ if
the cost decreases. Repeat until there is no decrease and return
$P$, assigning each row to a nearer string. There are at most
$\sum_i |I_i|$ strict decreases, since costs are integral.
At termination,
\[
 (1-3\eta)\cost(P)\le(1+2\eta)\OPT .
\]
Since $5\eta/(1-3\eta)\le\eps$, this proves the guarantee even
when $\OPT=0$.

\smallskip
\noindent\emph{Arbitrary alphabets.}
First we reduce the alphabet to at most $n+1$ symbols.
At an unrestricted column we need only the observed symbols.
Replacing an unused symbol by an observed one cannot increase
the cost. At a restricted column we give one number to each
observed symbol and a single further number to all other symbols
appearing in $\mathcal A_j$. For each distinct pair of numbers
in the resulting list we keep one original pair for decoding.
This preserves every comparison with an observed entry. A column
without observations can be filled independently and deleted.
These operations take polynomial time in the matrix dimensions
and the total length of the lists.

Let $s\le n+1$ be the maximum size of a reduced column alphabet.
Number the symbols in each column consecutively starting at one.
Replace symbol $a$
by the $a$th unit vector $e_a\in\{0,1\}^s$ and an unobserved entry
by $s$ unobserved entries. An interval $[l_i,r_i]$ becomes
$[s(l_i-1)+1,sr_i]$.
For any two numbers $a,b\in[s]$ the Hamming distance is
\[
                 d_H(e_a,e_b)=2\,\ind{a\ne b}.
\]
It is essential that each output block also be a unit vector.
For example, take the four unit vectors of length four as rows.
Two unit vectors leave at least two rows at distance two, whereas
the unrestricted pair $0000,1000$ has total cost three.

For each column $j$ and each allowed pair $(a,b)$ in its reduced
alphabet, put a path of length $s$ spelling $(e_a,e_b)$ between
the two boundaries of block $j$. Give these paths disjoint internal
vertices and identify the end of one block with the start of the
next. The resulting graph accepts precisely the encodings of feasible
pairs. Each assignment costs twice its original cost, so decoding
preserves the approximation ratio. There are $sm$ binary columns
and at most $ms^3$ arcs. The claimed running time follows.
\end{proof}

\subsection{The cost of a candidate solution}

For the rest of the proof the data are binary. Fix the current pair
$P=(P^0,P^1)$. Assign row $i$ to a nearer string $P^{a_i}$, breaking
ties in favor of zero. We call $a_i\in\{0,1\}$ the \emph{type} of
the row. Its corrected copy agrees with $P^{a_i}$ on $I_i$.
Let
\[
 Z_i=\{j\in I_i:x_{ij}\ne P^{a_i}_j\},\qquad
 z_i=|Z_i|,\qquad U=\sum_i z_i=\cost(P).
\]
For a candidate pair $C$, call a column \emph{split} if
$C^0_j\ne C^1_j$ and \emph{common} otherwise. Let $A$ be the number of
errors in the original rows at common columns, and $V$ the number of
changed entries at split columns. Both are sums of column costs.
For a type $a$ and label $b\in\{0,1\}$, let
\[
  D_{ab}=\{j:C^0_j\ne C^1_j,\ P^a_j\ne C^b_j\}.
\]
For each type these two sets partition the split columns. Write
\[
  p_{ib}=|I_i\cap D_{a_i b}|,\qquad
  X_{ib}=|Z_i\cap D_{a_i b}|,\qquad
  g_i=\min_b p_{ib},\qquad G=\sum_i g_i .
\]
The corrected copy of row $i$ incurs $p_{ib}$ errors at split
columns if assigned to $C^b$. Restoring an original bit at such a
column introduces one error if $P^{a_i}$ agrees with $C^b$ there
and removes one otherwise. We can therefore charge one for every
restored bit and subtract two for each of the $X_{ib}$ restorations
that remove an error.
Minimizing over the two labels gives
\begin{equation}\label{eq:id}
 \cost(C)= A+V+G+\sum_i f_i,\qquad
 f_i=\min_b\{p_{ib}-g_i-2X_{ib}\}.
\end{equation}
Thus $g_i$ is the cost of the corrected row on the split columns,
and $f_i$ is the adjustment after charging one for each change
there. We will approximate $G$ to relative error $\eta$.
For the adjustment we can afford an additive error proportional
to $G+U$. The following bounds explain both choices.
\begin{equation}\label{eq:basic}
       -2z_i\le f_i\le0,\qquad G\le\cost(C)+U .
\end{equation}
Every label has $p_{ib}\ge g_i$ and $X_{ib}\le z_i$, and a label
attaining $g_i$ gives a nonpositive correction. For the last bound, assign
the corrected rows the labels of the original rows under $C$.
The corrections can add at most $U$ errors.

\subsection{Minimizing both terms for the same pair}

Two dynamic programs evaluate the same word $C$. One accounts
for $G$, the other for $\sum_i f_i$. Each computation must give
an upper bound. For each word we need one computation in each
program for which the bound is nearly tight.

An \emph{ordered recursion} consists of finitely many states and
rules. Each rule has a cost and an ordered list of parts, each a
letter or a child state. A child always precedes its parent in a
fixed ordering of the states. A derivation starts at an allowed
root, chooses a rule at every state occurrence and concatenates
the words of its parts. An empty list spells the empty word.
The value of a derivation is the sum of its rule costs.

In the second program a computation is a path from any initial
vertex to any final vertex of a layered graph. Each arc carries a
letter and a cost. A path spells the sequence of its letters and
has value equal to the sum of its arc costs.

\begin{lemma}\label{lem:ref}
There is an ordered recursion with at most two parts per rule such
that every derivation spelling $C$ has value $W\ge G(C)$. For every
$C$ some derivation spelling it has $W\le(1+\eta)G(C)$.
\end{lemma}

\begin{lemma}\label{lem:corr}
There is a layered graph such that every accepting path spelling $C$
has value $F\ge\sum_i f_i(C)$. For every $C$ some such path has
\[
       F\le \sum_i f_i(C)+\eta\bigl(G(C)+U\bigr).
\]
\end{lemma}

Both constructions take time $(nm)^{\poly(1/\eta)}$ and are
independent of $\mathcal B$. We prove
Lemmas~\ref{lem:ref} and~\ref{lem:corr} in Sections~\ref{sec:tree}
and~\ref{sec:graph}, respectively. The path attaining the second
bound may depend on the entire pair $C$, including its last column.

\begin{proof}[Proof of Proposition~\ref{prop:improve} from Lemmas~\ref{lem:ref} and~\ref{lem:corr}]
Take the product of the graph of Lemma~\ref{lem:corr} with
$\mathcal B$. Pair vertices in the same layer and pair arcs with
the same letter, requiring both paths to be accepting. Keep the
cost of the first arc and add the contribution of the letter to
$A+V$. This preserves every path of Lemma~\ref{lem:corr} spelling
a feasible pair and excludes all other words.

Combine this graph with the ordered recursion of Lemma~\ref{lem:ref}
by the common-word construction of M\"omke~\cite[Theorem~15]{framework}.
This is the product construction for a grammar and a finite
automaton~\cite{bhps}, with additive costs.
A state $(u,p,q)$ asks for a derivation at $u$ spelling
the word of a path from $p$ to $q$. A rule with children $v,w$ tries
each intermediate vertex $t$ and uses the states $(v,p,t)$ and
$(w,t,q)$. For a letter we take a matching arc, and for the empty
word we require $p=q$. Take the minimum over the rules after adding
the rule cost and the costs of their parts. This increases the size
by a polynomial factor, with polynomial dependence on
$|\mathcal B|$ because every rule has at most two parts.
Backtracking from a minimum accepting root recovers a pair $C'$.

Every combined value $A+V+W+F$ is at least the true cost of its word
by~\eqref{eq:id}. Conversely, for an optimal pair $C^*$ we can
combine the two descriptions promised by the lemmas, since both
spell $C^*$. Hence
\[
\begin{aligned}
 \cost(C')&\le \cost(C^*)+\eta G(C^*)+\eta\bigl(G(C^*)+U\bigr)\\
          &\le (1+2\eta)\OPT+3\eta U ,
\end{aligned}
\]
where the second inequality uses~\eqref{eq:basic}. Recall that
$U=\cost(P)$.
\end{proof}

\section{Counting minority votes}\label{sec:tree}

We prove Lemma~\ref{lem:ref}. Our recursion will choose the split
columns and their bits. We first specify what it should charge for
a given choice. Section~\ref{sec:records} then shows how to compute
these charges while making the choice.

Fix a pair $C$ for the analysis and
remove its common columns. The observed part of each row is still
an interval in the remaining order. The vote of type $a$ at a split
column $j$ is the unique $b$ with $P^a_j=C^b_j$.
For a row $i$, denote its interval of split columns, in their new
order, by $J$. For $S\subseteq J$ let $g(S)$ be the minority count
of votes of type $a_i$ on $S$, with $g(\varnothing)=0$.
In particular $g(J)=g_i$. Fix a majority label $\alpha$ on $J$,
breaking all ties in favor of zero. We use repeatedly that
\begin{equation}\label{eq:maj}
 S\subseteq J,\quad |S|>2g_i
 \quad\Longrightarrow\quad
 \alpha\text{ is the unique majority on }S.
\end{equation}
Indeed, at most $g_i$ votes in $S$ can disagree with $\alpha$.

\subsection{Adding the votes at the ends of an interval}

We call a length \emph{dyadic} if it is a power of two.
Let $M$ be the smallest power of two at least $2m$. In a complete
binary tree with $M$ leaves numbered $0,\ldots,M-1$, place the $d$
split columns at consecutive ranks $o,\ldots,o+d-1$, in order.
The other leaves are empty. We try all $d\in\{0,\ldots,m\}$ and all
offsets $0\le o<M/2$. For the analysis of a fixed pair only the offset
will vary. We use half-open intervals for ranks. The $H$ ranks on
either side of a boundary $c$ are $[c-H,c)$ and $[c,c+H)$.
In particular the ranks at distance $H$ from $c$, counting outwards,
are $c-H$ and $c+H-1$.

For a power of two $H$, an $H$-tile is the rank interval of a tree
node with $H$ leaves. Write $J_H$ for the union of the $H$-tiles
contained in $J$. Passing from $J_{2H}$ to $J_H$ adds at most two
tiles, one at either end (Figure~\ref{fig:tiles}). Since
$J_1=J$ and $J_M=\varnothing$,
\begin{equation}\label{eq:tel}
 g_i=\sum_{H=1,2,4,\ldots,M/2}
          \bigl(g(J_H)-g(J_{2H})\bigr).
\end{equation}
Each summand lies in $[0,2H]$. Suppose we knew a subset of $J_{2H}$
of size greater than $2g_i$. By~\eqref{eq:maj}, counting the new
votes against its majority gives the summand exactly. We do not have
to know $g_i$ to perform this calculation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.395cm,y=.61cm,font=\small]
\draw[thick] (5,3.55)--(27,3.55);
\draw[thick] (5,3.37)--(5,3.73) (27,3.37)--(27,3.73);
\node[above] at (16,3.55) {$J$};
\foreach \x in {0,4,...,32}{\draw[black!20] (\x,-.45)--(\x,2.95);}
\foreach \y/\s/\a/\b/\l/\rr/\name in {2.35/4/8/24/8/24/J_4,1.15/2/6/26/8/24/J_2,-.05/1/5/27/6/26/J_1}{
  \node[anchor=east] at (-.6,\y) {$\name$};
  \fill[clay!21] (\a,\y-.34) rectangle (\b,\y+.34);
  \fill[navy!14] (\l,\y-.34) rectangle (\rr,\y+.34);
  \draw[black!45] (0,\y-.34) rectangle (32,\y+.34);
  \foreach \x in {0,\s,...,32}{\draw[black!45] (\x,\y-.34)--(\x,\y+.34);}
  \draw[navy,thick] (\a,\y-.34) rectangle (\b,\y+.34);
}
\foreach \x in {0,4,...,32}{\node[below] at (\x,-.48) {\footnotesize $\x$};}
\end{tikzpicture}
\caption{Rank boundaries for $J=[5,27)$. The complete $4$-tiles cover
$[8,24)$. At scale $2$ the two new tiles are $[6,8)$ and $[24,26)$.
At scale $1$ only the two end votes remain to be added.}
\label{fig:tiles}
\end{figure}

\subsection{Which majority to use}

Choose powers of two $r\ge 16$ and $B\ge4r$. We will take $r$ and
$B/r$ of order $1/\eta$. At scale $H$, partition the ranks into
tree blocks $Q$ of length $BH$, using just the root if $BH>M$.
Each block contains at most $B$ tiles at this scale. We can therefore
afford to keep their vote counts together. The two ends of a row
may belong to different blocks.

Consider a block $Q$ containing a new tile of the row. If $J$ lies
in $Q$, use the exact increment in~\eqref{eq:tel}. Otherwise $J$
continues across just one boundary $c$ of $Q$. Indeed, if it continued
across both, all of $Q$ would already belong to $J_{2H}$. Let $w_c$
be the unique tree node with midpoint $c$ and write $L$ for its
half-length. Since $c$ is a boundary of $BH$-blocks, $L\ge BH$.
The block $Q$ abuts $c$ on one side. Call the other half of $w_c$
the opposite half.

\begin{enumerate}
\item If $J$ extends beyond the opposite half, use the majority on
that whole half. Count the new votes in $Q$ against this label.
\item Otherwise $J$ lies in $w_c$ and crosses its midpoint. Read
each side of $J$ from $c$ outwards. If either side reaches
$h_0=rL/B$ ranks, use the majority on the first $h_0$ ranks
of such a side, preferring the left side in case of a choice.
Again count the new votes in $Q$ against this label.
\item If neither side reaches $h_0$, use the local increment
\[
           g(J_H\cap Q)-g(J_{2H}\cap Q).
\]
\end{enumerate}
Figure~\ref{fig:boundary} illustrates the three cases.
Denote by $R_i$ the sum of all contributions for row $i$.
The third rule may allow the two sides to use different labels.
For example, if all votes on the left are zero and all votes on the
right are one, each side separately costs zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.76cm,y=.64cm,font=\small]
\fill[black!6] (2,-.62) rectangle (14,4.92);
\fill[navy!10] (5,-.62) rectangle (8,4.92);
\foreach \x/\lab in {2/{c-L},8/c,14/{c+L}}{
 \draw[black!60] (\x,-.62)--(\x,4.97);
 \node[above] at (\x,5) {$\lab$};}
\draw[navy] (5,-.62)--(5,4.92);
\node[navy,above] at (6.5,5) {$Q$};
\foreach \y/\x/\z/\l in {4/5.7/15.5/1,2/5.7/10.3/2,0/6.9/9.1/3}{
 \draw[thick] (\x,\y)--(\z,\y);
 \fill (\x,\y) circle (1.7pt); \fill (\z,\y) circle (1.7pt);
 \node[left] at (1.7,\y) {Rule \l};}
\draw[pine,line width=3pt] (8,4)--(14,4);
\node[pine,above] at (11,4.06) {opposite half};
\draw[pine,line width=3pt] (6.5,2)--(8,2);
\node[pine,above] at (7.25,2.08) {$h_0$};
\foreach \x in {6.5,9.5} {\draw[clay,dashed] (\x,-.52)--(\x,1.06);}
\node[clay,anchor=west] at (9.78,.42) {both sides short};
\end{tikzpicture}
\caption{The block $Q$ contains the left end of $J$. The heavy segment
supplies the majority in the first two cases. In the last case we
compute the increase in the minority count on the left side alone.}
\label{fig:boundary}
\end{figure}

\subsection{The error in the increments}\label{sec:increments}

Rows with at most one split column are ordinary and have
$R_i=g_i=0$. For any other row let
$w$ be the least common ancestor of the extreme ranks of $J$.
Its midpoint separates $J$ into two nonempty intervals $S,T$, called
the arms of the row. Write $s=|S|$, $t=|T|$ and let $L$ be the
half-length of $w$. Call the row \emph{exceptional} if
\[
                L\ge B\quad\text{and}\quad \max\{s,t\}<rL/B.
\]
Otherwise the row is \emph{ordinary}. Only the midpoint of $w$ can
give rise to Rule~3. For $H>L/B$, one block contains all of $w$.
At $H\le L/B$ the midpoint of $w$ is a block boundary.

For an ordinary row compare our calculation at every scale with
the corresponding summand in~\eqref{eq:tel}. For an exceptional row
do the same at $H>L/B$. At $H\le L/B$, compare with
\begin{equation}\label{eq:separate}
       g(S_H)-g(S_{2H})+g(T_H)-g(T_{2H}),
\end{equation}
using the same tile notation as for $J$. Cutting at the midpoint
creates no new partial tiles, since $2H$ divides $L$. In particular
the new tiles are the same in both calculations.

\begin{lemma}\label{lem:increment}
At every scale with $rH>2g_i$ our calculation agrees with the
comparison above. Over all scales the absolute difference between
the two sums is at most $8g_i/r$.
\end{lemma}

\begin{proof}
Fix a scale. Call the interval whose increment we compare with a
\emph{target}. It is either $J$ or one of its arms.
When $J$ lies in one block, the exact computation applies.
In Rule~3, the row is exceptional and $c$ is the midpoint of $w$.
The arm on the side of $Q$ lies entirely in $Q$, since the row ends
there. The local increment is exactly the increment of this arm.

In each of the other rules, the block supplying the majority belongs
to the old $2H$-tiles of the target and has length at least $rH$.
For Rule~1, the endpoint in $Q$ belongs to $w_c$ and the other
endpoint lies outside $w_c$. Hence $w_c$ is strictly below $w$.
Its opposite half is fully observed and lies in the same arm as $Q$.
For Rule~2, $w_c=w$ and the row is ordinary. The first $rL/B$ ranks
form a complete dyadic block of length at least $rH$, aligned with
the $2H$-tiles.

Consequently, if $rH>2g_i$, the majority we use is $\alpha$ by
\eqref{eq:maj}, as are the majorities before and after the addition
in that target. The increment is exactly the number of new votes
against $\alpha$. This also covers a target with new tiles in two
blocks, since both use the same label. At any other scale both
totals lie in $[0,2H]$. Summing $2H$ over powers of two
$H\le 2g_i/r$ gives the bound.
\end{proof}

To see what is lost at an exceptional row, put
\[
    D(S,T)=g(S\cup T)-g(S)-g(T)\ge0 .
\]
This is the extra cost of requiring the same label on both arms.
With $h=2L/B$, the coarse increments telescope to $g(J_h)$ and
the finer ones to $g(S)-g(S_h)+g(T)-g(T_h)$. Their sum is
\begin{equation}\label{eq:jump}
    g_i-D(S,T)+D(S_h,T_h).
\end{equation}
In particular the last term is nonnegative and at most $g_i$.
To obtain an upper bound on the true cost we have to pay for
$D(S,T)$.

\subsection{Requiring one label on the two arms}\label{sec:joint}

We give a charge for exceptional rows only. For each dyadic $H\le s$
let $\beta_S(H)$ be the majority on the first $H$ ranks of $S$,
counted from the midpoint outwards. Put $H_s=2^{\floor{\log_2 s}}$,
let $\beta_S=\beta_S(H_s)$, and denote the minority count of this
prefix by $m_S$. Use the analogous notation for $T$.

\begin{lemma}\label{lem:pay}
For every exceptional row,
\[
 D(S,T)\le 4(m_S+m_T)
   +\sum_{\substack{H\le\min(s,t)\\ H\ \mathrm{dyadic}}}
         2H\,\ind{\beta_S(H)\ne\beta_T(H)} .
\]
The two terms on the right are at most $4g_i$ and $8g_i$, respectively.
\end{lemma}

\begin{proof}
The first $H_s$ votes give $\beta_S$ a lead of $H_s-2m_S$.
There are fewer than $H_s$ further votes. Thus even if $\beta_S$
loses the majority, using it on $S$ costs at most $2m_S$ more than
$g(S)$. If $\beta_S=\beta_T$, we can use this label on both arms.

Otherwise assume $s\ge t$. Using an optimal label of $S$ on both
arms shows $D(S,T)\le t$. At $H=H_t$ the joint comparison pays
$2H>t$ if the two majorities differ. If they agree, the majority
on the first $H$ votes of $S$ differs from $\beta_S$. At least
$H/2$ of these votes count towards $m_S$, so $4m_S\ge2H>t$.

The two prefixes are disjoint, giving $m_S+m_T\le g_i$.
Whenever the joint comparison contributes, one of the two majorities
differs from $\alpha$. By~\eqref{eq:maj}, $H\le2g_i$.
Summing $2H$ up to that scale gives at most $8g_i$.
\end{proof}

\paragraph{Counting the rows that reach both sides.}
For a fixed node $w$ and type, all its exceptional rows see the
same two majority bits at scale $H$ whenever they reach $H$ on both
sides. It remains to count these rows. The two columns at distance
$H$ from the midpoint can be very far apart in the tree. Storing
both column indices for every $H$ would take $O(\log^2(2nm))$ bits
at $w$.

Let $n_H$ be the required number. We describe all the counts
together in $O(\log(2nm))$ bits, allowing an overestimate. Every accepted
description must have $\widehat n_H\ge n_H$ for all $H$.
For any fixed placement of the columns there will be one with
$\widehat n_H\le2n_H$ for all $H$, including those with $n_H=0$.

Start with the set $E$ of exceptional rows of the given node and
type. At $H=1,2,4,\ldots,L$, order the current $E$ once by increasing
$l_i$ and once by decreasing $r_i$, using indices to break ties.
Guess a prefix in each order. The first must contain every row in
$E$ reaching $H$ on the left, the second every row reaching $H$ on
the right. For instance, on the left we test whether rank $c-H$ is occupied
by a column $j\ge l_i$, where $c$ is the midpoint. This suffices
since all rows under consideration cross $c$. On the right we
test rank $c+H-1$ and require $j\le r_i$. Replace $E$ by the intersection of the prefixes and set
$\widehat n_H=|E|$. Every row reaching $H$ on both sides reached
all smaller scales on both sides. Induction therefore gives the
required upper bound on the true count.

To limit the number of choices, guess nonincreasing powers of two
$q_H\le n$, also allowing a final sequence of zeros. The two prefix
lengths must be multiples of $\max\{1,q_H/2\}$ or the full length.
Require $q_H\le\widehat n_H\le 3q_H$.
For the desired description take the largest power $q_H\le n_H$,
or zero if $n_H=0$. In the old $E$, the two sets of rows reaching
$H$ on their respective sides are exact prefixes, since every row
crosses the midpoint. Their intersection has size $n_H$. Round each
length up to the next permitted length, keeping permitted lengths
unchanged. At unit stride this is exact. Otherwise fewer than $q_H$
extra rows enter the intersection, giving both size bounds.

Encode the exponents by their initial value and successive drops in
unary, using a separate marker for zero. This uses $O(\log(2nm))$ bits.
Once the preceding choices are known, so is $E$. Each next prefix
length can be specified by its index among the permitted lengths in
\[
 O\left(1+\log_2\frac{|E|+1}{q_H+1}\right)
\]
bits, since $|E|\ge q_H$ for a valid choice. After the first scale
$|E|\le 3q_{H/2}$. The logarithms telescope up to a constant per
scale, starting with $|E|\le n$. Hence we can enumerate the
descriptions in polynomial time. The two orders are restrictions of
orders known before we choose the split columns.

\subsection{A relative bound}

Let $R=\sum_i R_i$. Write $P_{\rm exc}$ for the sum of the charges of
Lemma~\ref{lem:pay}, using $\widehat n_H$ in place of $n_H$ for
each joint comparison. Let $G_{\rm exc}$ be the sum of $g_i$ over
exceptional rows. For every description passing the tests,
Lemma~\ref{lem:increment}, \eqref{eq:jump} and Lemma~\ref{lem:pay}
give
\[
             R+P_{\rm exc}\ge(1-8/r)G .
\]
For the description with $\widehat n_H\le2n_H$, the charge is at most
$(4+2\cdot8)G_{\rm exc}$. The positive term in~\eqref{eq:jump}
is at most $g_i$, so
\begin{equation}\label{eq:upperR}
             R+P_{\rm exc}\le(1+8/r)G+21G_{\rm exc}.
\end{equation}

Fix the pair $C$ and choose $o$ uniformly among the $M/2$ offsets.
For an interval of $q\ge2$ ranks to be exceptional, it must cross
the midpoint of a node of half-length $L>qB/(2r)$.
At a given $L$ these midpoints are spaced $2L$ apart. At most $q-1$
offsets per period give a crossing. Our range is a whole number of
periods, except at the root where it is half a period. Thus the
probability is at most $(q-1)/L$ for this $L$. Summing over the
dyadic half-lengths gives probability at most $4r/B$. In particular
$\E G_{\rm exc}\le(4r/B)G$.

Use the value
\[
                 W=\frac{R+P_{\rm exc}}{1-8/r}.
\]
It always dominates $G$. Choose $r$ and $B$ as the smallest powers
of two with $r\ge64/\eta$ and $B\ge256r/\eta$, respectively.
For some enumerated offset and description, \eqref{eq:upperR} gives
\[
  W\le\frac{1+8/r+84r/B}{1-8/r}G\le(1+\eta)G .
\]
This holds also for $G=0$. The random offset is used only to prove
the existence of a suitable description.

\subsection{An ordered recursion of polynomial size}\label{sec:records}

We describe how to compute the preceding quantities while choosing
the split columns. In particular we must be able to identify the
relevant rows before knowing both endpoints in rank order.

\paragraph{Information at a node.}
For fixed $d,o$, the occupied ranks are prescribed. Each occupied
leaf chooses a physical column and one of the pairs $01,10$.
The basic information at a node consists of its first and last
occupied columns, the preceding and following occupied columns
outside it, and the vote counts of each type in its block.
We use sentinels for absent columns. Empty blocks still have the
two exterior neighbors. At a parent require the occupied columns
of the children to be in strictly increasing order, add their counts
and take the extreme columns of their concatenation. A child
inherits the exterior neighbor on its outer side. On the inner side
use the nearest column in its sibling, inheriting the corresponding
parent neighbor if the sibling is empty. With exterior sentinels
at the root and votes computed at occupied leaves, these conditions
force the basic information to be correct.

A tile lies in $J$ if it has no empty rank and its two extreme
columns lie in $I_i$. Thus on seeing all $H$-tiles of $Q$ we know
the new tiles and the local increment. If there is a new tile,
the two exterior neighbors tell us whether the row continues beyond
$Q$. A row has $w$ as the least common ancestor of its extreme ranks
precisely when it observes the two ranks next to the midpoint and
neither exterior neighbor of $w$. These tests all use the interval
property. Testing for a new tile first avoids having to decide from
the extremes alone whether a row is wholly internal to a block.

\paragraph{Information at a boundary.}
A boundary $c$ can serve as the midpoint of a large node and
as the end of blocks far below it. To make the same information
available at all these blocks, we keep one record at $c$. It contains the basic
information down to $\log_2 B+1$ levels below that node, or down to
the leaves if closer. For each type include the two majority bits
for every dyadic length up to the half-length, on the blocks abutting
$c$. Finally include the description of the upper counts from
Section~\ref{sec:joint} for each type. Copy this record along the
two paths of blocks abutting $c$, checking equality across each tree
edge. A node thus needs only the records at its two exterior
boundaries and its own midpoint.

Check the basic information of a record against the corresponding
nodes below its midpoint node. At each abutting block check its
majority bits and its side of the prefix test. A block with an
empty rank is never fully reached, and a majority bit for such a
block can be fixed arbitrarily. The information at the midpoint
identifies the exceptional rows, since the threshold $rL/B$ is a
dyadic length visible in the record when $L\ge B$. We can now
evaluate the joint charges at the midpoint. For the individual
charge $4m_S$, the abutting block of length $H$ recognizes
$H=H_s$ by testing whether the arm reaches $H$ but not $2H$,
using its parent when $H<L$. At $H=L$ only the first test is needed.
The vote counts of this block give $m_S$. The other arm is treated
in the same way.

The same records suffice for Rules~1--3. In particular the opposite
exterior neighbor of $w_c$ tests extension beyond its opposite half,
and the record gives both majorities at distance $rL/B$.
All row tests and charges can be evaluated by scanning the input.
No choices are stored for individual rows.

\paragraph{States and output.}
Each node now has $O(B\log(2nm))$ bits of information. Each check or
charge uses nodes within distance $\log_2 B+O(1)$ of a single node.
For scales with $BH>M$, the root sees at most $B$ tiles at the
required level. Take as a state at a node an assignment of all the
information in this neighborhood. Check the conditions and add the
charges centered there, and allow as children any two states that
agree with it on their overlaps. This is sufficient since the
neighborhoods containing a given node form a connected subtree.
The tree has maximum degree three, so a neighborhood contains
$O(B)$ nodes. Enumerating all states and rules takes time
$(nm)^{\poly(1/\eta)}$.

To spell the entire word, let a leaf with physical column $j$ and
predecessor $i$ first emit arbitrary common letters $00,11$ at
$i+1,\ldots,j-1$, followed by its split letter. Use $i=0$ at the
first occupied leaf. Empty leaves emit nothing. A new start rule
concatenates the dissection root and the common suffix after the
last split column, using all $m$ columns for the suffix if $d=0$.
A run of common letters is generated by a state indexed by
its endpoints, emitting one letter and recursing on the remaining
run. All rules have at most two parts. Taking the union over $d,o$
completes the proof of Lemma~\ref{lem:ref}. All rule costs are
integer multiples of $1/(r-8)$, so summing and comparing them
uses polynomially many bits.

\section{Accounting for the changed entries}\label{sec:graph}

We prove Lemma~\ref{lem:corr}. Recall that the term $f_i$ in
\eqref{eq:id} is the smaller of the two numbers
\[
                        p_{ib}-g_i-2X_{ib}.
\]
Suppose we knew the better label $b$ as we read the row. We could
collect a discount of two whenever we encounter a column of
$Z_i\cap D_{a_i b}$, leaving only $p_{ib}-g_i$ to be paid at the end.
The difficulty is to make the same choice at all these columns.
For example, collecting the discounts of both labels may give a value
strictly below $f_i$.

We use two kinds of information. Counters estimate $p_{ib}$ and tell
us which blocks of the sequence $D_{a_i b}$ lie in the row. For each
such block a short vector helps us estimate how many of its columns
belong to $Z_i$. These vectors are guesses. They will be used only
to select a label. We give a discount only at a split column where the original bit
differs from its corrected copy and agrees with the chosen string.

\subsection{Two counters per label}

A row with $z_i=0$ has $f_i=0$. We give it no counters, set its
contribution to $F$ and its number of failed tests to zero, and
omit it from the sums in this section. For the remaining rows put
\[
    h_i=\ceil{\log_2 z_i},\qquad H_i=2^{h_i},\qquad
    S=\sum_{i:z_i>0} H_i\le2U .
\]
Choose a power of two $L\ge8$, to be fixed later. At level
$h=0,\ldots,\ceil{\log_2 m}$ use stride and cap
\[
       \Delta_h=\max\{1,2^h/L\},\qquad
       K_h=L2^h/\Delta_h\le L^2.
\]
For each pair $(a,b)$ take every $\Delta_h$-th column of $D_{ab}$
in order as an event at level $h$. Each stride divides the next,
so the event sets are nested. We call the sequence of sets for a
fixed $(a,b)$ a \emph{stream}. The choice of stride lets us count
up to $K_h\Delta_h=L2^h$ columns using a cap of at most $L^2$. Of the four streams, row $i$ uses only
$(a_i,0)$ and $(a_i,1)$ at level $h_i$. At cut $j$, just after
column $j$, we keep the exact prefix count $c_{ab}(j)=|D_{ab}\cap[1,j]|$.
Cut zero precedes all columns and $c_{ab}(0)=0$.
The number of events through cut $j$ at level $h$ is
$\floor{c_{ab}(j)/\Delta_h}$.

Fix one row and label, put $K=K_{h_i}$ and let $e_j$ indicate an
event at its level. At cuts $l_i-1\le j\le r_i$ propose counts
$A_j,B_j\in\{0,\ldots,K\}$ for the events in $[l_i,j]$ and
$[j+1,r_i]$, respectively, each capped at $K$. Test the equalities
\begin{equation}\label{eq:checks}
\begin{aligned}
 A_{l_i-1}&=0, &B_{r_i}&=0,\\
 A_j&=\min\{K,A_{j-1}+e_j\},&
 B_{j-1}&=\min\{K,B_j+e_j\} \qquad(l_i\le j\le r_i).
\end{aligned}
\end{equation}
Row $i$ is present at the cuts $l_i-1,\ldots,r_i$. Let $E_i$ count
the failed tests of the row, counting each endpoint and update
equality separately for each label.

\begin{lemma}[Counter lists, {\cite[Theorem~7 and Corollary~8]{framework}}]
\label{lem:lists}
At each cut we can enumerate a list of simultaneous proposals for
all rows present at that cut. The lists are independent of $C$.
An entry takes $O(L^2\log(2L)\log(2nm))$ bits, and enumeration takes
time polynomial in the input size and the number of possible codes.
For every $C$ one can choose an entry at each cut with
\begin{equation}\label{eq:fail}
                     \sum_i H_i E_i\le 2S/L .
\end{equation}
\end{lemma}

In the cited results take intervals
$(l_i-1,r_i]$, prices $H_i$, maximum cap $L^2$ and tolerance $1/L$.
Each row occurs in just two of our four streams, which accounts for
the factor two. Appendix~\ref{app:counters} gives a direct proof for
these prices. The general counter results and the common-word
construction used in Section~\ref{sec:improve} are also formalized
in Lean~4~\cite{frameworklean}.

For one of the two streams of a row write $\Delta=\Delta_{h_i}$,
$q_j=\floor{c_{a_i b}(j)/\Delta}$ and report at cut $j$
\[
   T_b=\min\{K,A_j+B_j\},\qquad
   (u_b,v_b)=(q_j-A_j,q_j+B_j)\quad\text{if }T_b<K.
\]
Call a label \emph{available} if $T_b<K$. Two consecutive reports
agree whenever the two updates between them pass. Indeed, both
capped sums are then $\min\{K,A_{j-1}+e_j+B_j\}$. Below the cap
the changes in $q_j,A_j,B_j$ are $e_j,e_j,-e_j$, respectively.
Thus if $E_i=0$, a decision based on these reports and fixed data
of the row is constant throughout the row. In this case the two
endpoint tests and the update equations force the proposed counts
to be the true capped counts.

\subsection{Choosing a label and charging its errors}\label{sec:pay}

Suppress the row index and write $H=H_i$, $z=z_i$,
$\bar p_b=\Delta T_b$, and $\bar g=\min_b\bar p_b$. Let $d=0$ if
$\Delta=1$ and $d=\Delta$ otherwise, so $d\le H/L$.
When the tests pass throughout the row,
\[
 \bar p_b=\Delta\min\left\{K,
     \floor{\frac{c_{a_i b}(r_i)}{\Delta}}-
     \floor{\frac{c_{a_i b}(l_i-1)}{\Delta}}\right\}.
\]
Before capping, the rounding changes $p_{ib}$ by at most $d$.
In particular $\bar g\le g_i+d$, and
$|\bar p_b-p_{ib}|\le d$ for every available label.

Suppose that for each available label we have an estimate
$\widehat X_b\in[0,z]$ of $X_{ib}$ that stays constant on any row
with $E_i=0$. At each cut choose the least score among
\begin{equation}\label{eq:score}
        0\quad\text{and}\quad
        \bar p_b-\bar g-2\widehat X_b
           \quad(b\text{ available}),
\end{equation}
breaking ties consistently. The first option, denoted by $*$, forgoes
all discounts. The row contributes the sum $F_i$ of three charges.
\begin{enumerate}
\setlength{\itemsep}{.1em}
\item At column $j\in I_i$, use the choice at cut $j$.
If it is $b\ne *$ and $j\in Z_i\cap D_{a_i b}$, charge $-2$.
\item At cut $r_i$, if the choice is $b\ne *$, charge
$\bar p_b-\bar g+2d$.
\item Charge $2H$ for each failed test in~\eqref{eq:checks}.
\end{enumerate}

\begin{lemma}\label{lem:safe}
For every choice of proposals and estimates as above, $F_i\ge f_i$.
If $E_i>0$, then $F_i-f_i\le8H E_i$.
\end{lemma}
\begin{proof}
The discounts total at most $2z$ in absolute value, even if the
choice changes. Thus a single failure gives $F_i\ge2H-2z\ge0\ge f_i$.
The terminal charge is at most $2z+2d$ since a chosen label has
score at most zero. As $f_i\ge-2z$, this also gives
$F_i-f_i\le 2HE_i+4z+2d\le8HE_i$ for $E_i>0$.

If there is no failure the choice is constant. The option $*$ costs
zero. An available label $b$ pays
\[
   \bar p_b-\bar g+2d-2X_{ib}\ge p_{ib}-g_i-2X_{ib}\ge f_i .
\]
No accuracy guarantee on $\widehat X_b$ was used.
\end{proof}

\subsection{Estimating intersections with the changed positions}

We now specify the estimates. At level $h$ partition the columns of
$D_{ab}$, in their order, into blocks of $\Delta_h$ elements, numbered
from one. The event of a block is its last element. Ignore the final
incomplete block. Store a symbol for each block number from $q_j-K_h$
through $q_j+K_h$ at cut $j$, where $q_j=\floor{c_{ab}(j)/\Delta_h}$.
Guess the final values $c_{ab}(m)$ and check them at the end, so
indices outside the sequence of complete blocks can use a fixed zero
symbol. Require consecutive windows to agree on their overlap.

A symbol will contain a short vector of rounded sums of signs,
defined below. For an available label use the symbols with indices
\[
     u_b+2,\ldots,v_b\quad\text{if }\Delta>1,\qquad
     u_b+1,\ldots,v_b\quad\text{if }\Delta=1.
\]
An empty range is allowed. All these indices lie in the window.
For a row with $E_i=0$, $u_b$ and $v_b$ are the numbers of complete
blocks through cuts $l_i-1$ and $r_i$, respectively. At stride greater than one we drop
the first possibly partial block and any elements after the last
complete block through $r_i$ (Figure~\ref{fig:blocks}). Thus the union
$Y$ of the retained blocks lies in $I_i\cap D_{a_i b}$ and misses
at most $2d$ of its elements. Also $|Y|\le K\Delta=LH$.
Even for guesses unrelated to the actual block contents, agreement
on the overlap makes the selected symbols constant throughout any
row with $E_i=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.54cm,y=.62cm,font=\small]
\draw[black!50] (0,0)--(24,0);
\fill[clay!13] (6,-.41) rectangle (8,.41);
\fill[pine!15] (8,-.41) rectangle (16,.41);
\fill[clay!13] (16,-.41) rectangle (19,.41);
\foreach \x in {0,4,...,20}{
 \draw[black!60] (\x,-.41) rectangle (\x+4,.41);
 \foreach \y in {.5,1.5,2.5}{\fill[black!55] (\x+\y,0) circle (1.45pt);}
 \fill[navy] (\x+3.5,0) circle (2.35pt);}
\foreach \x/\n in {2/1,6/2,10/3,14/4,18/5,22/6}
  \node[below] at (\x,-.44) {$\n$};
\draw[thick] (6,.52)--(6,1.02)--(19,1.02)--(19,.52);
\node[above] at (12.5,1.03) {elements in the row};
\draw[pine,thick] (8,-1.15)--(8,-1.43)--(16,-1.43)--(16,-1.15);
\node[below,pine] at (12,-1.43) {retained blocks};
\end{tikzpicture}
\caption{A stream with stride four. The dots are elements of $D_{ab}$
in order, irrespective of their spacing in the input. The row contains
events $2,3,4$, so $u_b=1$ and $v_b=4$. Only the symbols of blocks
$3$ and $4$ enter the estimate. The discounts use all observed elements.}
\label{fig:blocks}
\end{figure}

\begin{lemma}\label{lem:sketch}
One can enumerate at most $(2m)^{\poly(L)}$ seeds, each shared
by all rows, types and levels, and use $\poly(L)$ bits per symbol.
For fixed $C$ and proposals, there are consistent symbols for
each seed such that, for a uniform seed, every row with $E_i=0$
and each available label satisfy
\[
         \E|\widehat X_b-X_{ib}|\le 2d+H/L .
\]
\end{lemma}

\begin{proof}
Each seed specifies a family of signs. We use the random sign method of
Alon, Matias, and Szegedy~\cite[proof of Theorem~2.2]{ams}
and the inner product estimate of Alon, Gibbons, Matias, and
Szegedy~\cite[Lemma~4.4]{agms}. For four-wise independent uniform
signs $\sigma_j$ on the physical columns put
$\Phi_\sigma(A)=\sum_{j\in A}\sigma_j$. Then
\[
 \E[\Phi_\sigma(Z_i)\Phi_\sigma(Y)]=|Z_i\cap Y|,\qquad
 \operatorname{Var}(\Phi_\sigma(Z_i)\Phi_\sigma(Y))
       \le 2|Z_i||Y|\le 2LH^2 .
\]
Indeed the diagonal terms give the intersection size. In the square
of the remaining sum, only equal or reversed ordered pairs contribute.
Averaging $s=8L^3$ independent copies gives expected absolute error
at most $H/(2L)$.

Storing the sums of signs exactly for each block at every level
could take too many bits. At level $h$ put $R_h=2^{\ceil{h/2}}$, so
$\sqrt H\le R_h\le\sqrt{2H}$ for a row of this level. For each
block $J'$ and copy, clip $\Phi_\sigma(J')$ to $[-sR_h,sR_h]$ and
round to the nearest multiple of $R_h/s$, using the same $s=8L^3$.
The root mean square error of this operation is at most
\[
 \frac{\sqrt{\E \Phi_\sigma(J')^4}}{sR_h}+\frac{R_h}{s}
 \le\frac{\sqrt3+\sqrt2}{s}\sqrt H
 \le\frac{\sqrt H}{2L^3}.
\]
For the first term use $(|x|-sR_h)_+\le x^2/(sR_h)$ and
$\E \Phi_\sigma(J')^4\le3|J'|^2$, which follows by expanding the
fourth power. Here $|J'|=\Delta\le H$.

A symbol consists of these $s$ rounded values in units of $R_h/s$.
For each copy sum the indicated block values and multiply by the
exact $\Phi_\sigma(Z_i)$ computed from the input. Average the products
and clip the answer to $[0,z_i]$. There are at most $L^2$ blocks.
By the triangle inequality in $L_2$ and Cauchy--Schwarz the additional
expected absolute error per copy is at most
\[
     \sqrt{|Z_i|}\, L^2\,\frac{\sqrt H}{2L^3}\le\frac{H}{2L}.
\]
The same bound holds after averaging. The omitted elements cost
at most $2d$, and clipping cannot increase the error.

To obtain an explicit family of seeds, choose $m$ vectors in $\mathbb F_2^p$ greedily,
avoiding at each step all sums of at most three earlier vectors,
including the empty sum. Take the least $p$ with
$2^p>1+m+m^2+m^3$. Every set of at most four vectors is linearly
independent. Their inner products with a uniform $p$-bit word,
mapped to signs, have the required distribution. Enumerate all
$s$-tuples of such words. For the asserted choice of symbols use
the same rounded vector at every occurrence of a block. The
algorithm need not verify that a guessed symbol is the rounded
vector of its block. Any symbols in the specified range give an
estimate in $[0,z_i]$ after clipping, so Lemma~\ref{lem:safe}
applies. The rounded vectors are needed only to prove the existence
of a path of small cost.
\end{proof}

\subsection{The cost of a path}

Fix $C$, take the proposals of Lemma~\ref{lem:lists}, and for each
seed use the symbols of Lemma~\ref{lem:sketch}. The proposals are
fixed before we choose the seed. Rows with a failed test contribute
at most $8\sum_i H_iE_i\le16S/L$ to the excess by Lemma~\ref{lem:safe}.

Consider a row with $E_i=0$. If $g_i\ge(L-3)H$, the terminal charge
and $-f_i$ together are at most $6H\le6g_i/(L-3)$.
Otherwise a minimizer $b^*$ in~\eqref{eq:id} satisfies
\[
           p_{ib^*}\le g_i+2z<(L-1)H .
\]
It is available because the cap in original units is $LH$
and the rounding error is at most $d$. A minimizer of $p_{ib}$
is also available and $|\bar g-g_i|\le d$, since a capped value
is greater than $g_i$.

Write $e_b=|\widehat X_b-X_{ib}|$ for the available labels.
The score of $b^*$ in~\eqref{eq:score} is at most
$f_i+2d+2e_{b^*}$. We choose a score no larger. When a label $b$
is chosen, the amount paid exceeds its score by at most $2d+2e_b$.
For $*$ the two values coincide. The choice itself depends on the
estimates, so we sum the errors over all available labels. This gives
\[
 \E[F_i-f_i]\le4d+4\sum_{b\ \mathrm{available}}\E e_b
       \le 4d+8(2d+H/L)\le 28H/L .
\]
Consequently, for $F=\sum_iF_i$,
\[
       \E F-\sum_i f_i \le \frac{6}{L-3}G+\frac{44}{L}S
                              \le \eta(G+U)
\]
if $L$ is the smallest power of two at least $128/\eta$.
We used $S\le2U$. Some enumerated seed thus gives the required path.

\paragraph{Graph size and construction.}
Take a separate layered graph for each seed. At cut $j$ a vertex
specifies the four prefix counts, their guessed final values, one
joint counter entry, and the symbol windows at all levels of all
streams. Initial vertices have zero prefixes, and final vertices
must realize the guessed totals. An arc from cut $j-1$ to cut $j$ carries
the two bits of column $j$. Check the prefix updates,
keep the guessed totals unchanged,
and require agreement of symbols on overlapping windows. Counter tests
may fail. Charge for failed updates on this arc and for failed
endpoint tests on the first and last arcs of the row, respectively.
The discounts and terminal charge use the choices at cut $j$.
All these costs can be computed by scanning the input and decoding
the two entries. There are no variables for the individual choices
of active rows.

Each stream has $O(\log(2nm))$ levels and at most $2L^2+1$ symbols
per level. Together with the counts and the bound in
Lemma~\ref{lem:lists}, this gives $O(\poly(L)\log(2nm))$ bits per
vertex. The rounding units are dyadic, and the scores use only
sums and products of polynomially many rational numbers of polynomial
bit length with a common power-of-two denominator. Enumerating all
seeds, vertices and pairs of vertices at consecutive cuts takes time
$(nm)^{\poly(1/\eta)}$. If every $z_i$ is zero, take a graph
accepting all words at zero cost. This proves Lemma~\ref{lem:corr}
and completes the proof of Theorem~\ref{th:main}.

\section{Consequences for interval observations}\label{sec:consequences}

In the following applications it suffices that \emph{some} order
of the columns makes the observations of each row consecutive.
Form the $0$--$1$ matrix with a one precisely at each observed entry.
The consecutive ones algorithm of Booth and
Lueker~\cite[Theorem~6]{booth}, applied to its transpose, finds such
a column order whenever one exists. After solving the reordered
instance we undo the permutation.

The interval assumption allows arbitrarily many missing coordinates
per row. A different line of work bounds this number by a parameter
$\Delta$ and allows arbitrary positions. For fixed $k$ and $\Delta$,
Eiben et al.~\cite{eiben} gave a randomized efficient PTAS for
$k$-means with squared Euclidean distances on the observed coordinates.
Cho and Oh~\cite{cho} obtained running time $O(nm)$ for fixed
$k,\Delta,\eps$.

\subsection{Two forms of rank-one approximation}

For complete binary data, Fomin et
al.~\cite[Definition~1 and Theorem~1]{fomin} gave a deterministic
PTAS for Binary Constrained Clustering with a fixed number of centers.
For two centers their coordinate relations are precisely our
lists $\mathcal A_j$. Two natural choices of these lists require
the fitted matrix to be an outer product.

\begin{corollary}\label{cor:rank}
Let $X$ be an $n\times m$ matrix with consecutive observations in
each row and observed entries in $D$. For $D=\{0,1\}$ and for
$D=\{-1,1\}$ there is a deterministic PTAS for
\[
  \min_{u\in D^n,\, v\in D^m}\sum_{i=1}^n\sum_{j\in I_i}
                      \ind{x_{ij}\ne u_i v_j}.
\]
\end{corollary}

\begin{proof}
For bits use $C^0=0^m$ and $C^1=v$, so the permitted pairs are
$00,01$. Giving row $i$ label $u_i$ fits exactly $u_iv_j$ at $j$.
Conversely every such product is attained this way.

For signs encode $+1$ by zero and $-1$ by one. Multiplication then
becomes exclusive-or. Require opposite bits at every column,
so that $C^0$ encodes $v$ and $C^1$ encodes $-v$. The row label
encodes $u_i$. Both correspondences preserve the number of errors,
so the extension to prescribed pairs applies.
\end{proof}

The binary case is also the fixed-haplotype variant of Goblet et
al.~\cite{goblet}, since flipping entire columns can turn the given
haplotype into $0^m$. For complete matrices, approximation schemes
for bounded Boolean rank and for bounded rank over $\mathbb F_2$
were given by Ban et al.~\cite{ban} and Fomin et
al.~\cite[Corollaries~1 and~2]{fomin}. For arbitrary observation patterns, Beckerleg
and Thompson~\cite[Theorem~1]{bt} give a factor-two bound for
binary rank one, extending the LP approach of Shen, Ji, and
Ye~\cite{shen} for complete matrices.

The sign case is the minimization version of the Gale--Berlekamp
switching game on a board whose bulbs in each row are consecutive.
A lit bulb represents $-1$. Switching a row or column multiplies
its entries by $-1$, so the remaining lit bulbs are exactly the
errors of the product. For the full square board, Roth and
Viswanathan~\cite{rv} proved NP-hardness and Karpinski and
Schudy~\cite[Theorem~1]{ks} gave a randomized linear-time
approximation scheme.

Equivalently, put a variable at each vertex of a simple bipartite graph
and an equation $y_i+z_j=b_{ij}$ over $\mathbb F_2$ on each edge $ij$.
The sign case minimizes the number of violated equations by taking
the observed sign at $ij$ to be $(-1)^{b_{ij}}$ and the factors to be
$(-1)^{y_i}$ and $(-1)^{z_j}$. The graphs covered are precisely the
\emph{convex bipartite graphs}, in which one color class can be ordered
so that every neighborhood on the other side is consecutive.
We use the ordered class for the columns.

\subsection{Manhattan two-median}

For complete data, Ostrovsky and Rabani~\cite{or} use an embedding
into the Hamming cube. Here we expand each coordinate separately so
as to preserve the intervals. We must also control the number of
columns when the coordinates have very different magnitudes.

\begin{corollary}\label{cor:man}
Suppose row $i$ specifies rational coordinates $x_{ij}$ for $j\in I_i$,
where $I_i$ is an interval. There is a deterministic PTAS for
\[
      \min_{C^0,C^1\in\mathbb R^m}
      \sum_i\min_{b\in\{0,1\}}\sum_{j\in I_i}|x_{ij}-C^b_j|.
\]
For fixed accuracy the running time is polynomial in the binary
encoding length, including the coordinates.
\end{corollary}

\begin{proof}
Fix $0<\eps\le1$. At coordinate $j$, sort the distinct observed values
$a_1<\cdots<a_{p_j}$. For $t<p_j$ introduce the binary column
$\ind{x_{ij}>a_t}$ of weight $w=a_{t+1}-a_t$. A row observing $j$
sees the entire block, and other rows see none of it. Consecutiveness
is preserved. Coordinates with at most one observed value need
no columns.

Fix an assignment of rows to two classes. In either class an observed
median minimizes the absolute deviations in a coordinate. Its
threshold bits are simultaneously majorities in all the binary
columns of that coordinate, allowing ties. A class without observations
there costs zero. Thus the best cost of the assignment is
\begin{equation}\label{eq:threshold}
                       \sum_{\ell=1}^p w_\ell d_\ell ,
\end{equation}
where we index all threshold columns together, $p$ denotes their
total number and $d_\ell$ is the sum of the two minority counts in
column $\ell$. Conversely, given any assignment in the binary instance
we can take coordinate medians to attain~\eqref{eq:threshold}.
The returned binary centers need not themselves be threshold vectors.

It remains to remove the weights. If $p=0$, one vector fits every row. Assume $p>0$.
Put $M=np$ and take a reciprocal power of two
$\eps/8<\delta\le\eps/4$. For each distinct weight $W$, put
$\tau=\delta W/M$ and replace a threshold column of weight $w$ by
\[
       \begin{cases}
           \ceil{w/\tau} & w\le W,\\
           \ceil{4M^2/\delta} & w>W
       \end{cases}
\]
consecutive copies. Run Theorem~\ref{th:main} with accuracy $\delta$
and take medians for the resulting assignment. Keep the best true cost.

If the optimum is zero, all minority counts vanish for an optimal
assignment and every run finds such an assignment. Otherwise choose
$W$ to be the largest weight with $d_\ell>0$ in a fixed optimum.
Then $W\le\OPT\le MW$.

In units of $\tau$ the optimum assignment
costs at most $\OPT/\tau+M$, since $\sum_\ell d_\ell\le M$.
The returned assignment, after optimizing its binary centers, costs
at most
\[
       (1+\delta)(\OPT/\tau+M)
        \le (1+\delta)(M^2/\delta+M)<4M^2/\delta.
\]
It therefore pays nothing on columns of weight greater than $W$.
All other weights were rounded up. Multiplying by $\tau$ bounds the
true cost by $(1+\delta)(\OPT+\delta W)\le(1+\eps)\OPT$.
The number of copies is polynomial in $n,p,1/\eps$ regardless of
the ratios of the weights. Sorting, taking differences and comparing
the resulting costs use polynomial bit complexity.
\end{proof}

\paragraph{More than two solution strings.}
In $q$-ploid MEC~\cite[Section~6]{bon} we seek $q$ strings and
assign each row to the closest of them on its observed entries.
Does the gapless problem admit a PTAS for every fixed $q>2$?
Already for three binary strings, a nonconstant column can agree
with two of them. Both can then have zero cost on an arbitrarily
long block. The majority argument~\eqref{eq:maj} no longer determines
which label to use.

\section*{Use of AI}
OpenAI's ChatGPT and Codex were used extensively to develop and check
the arguments, search the literature, and prepare the manuscript and
figures.

\appendix
\section{Counter lists for the prices used here}\label{app:counters}

We specialize the construction of~\cite[Theorem~7]{framework} to
prices $H_i=2^{h_i}$.
These prices allow us to use integer masses that are monotone in
the level.

\begin{proof}[Proof of Lemma~\ref{lem:lists}]
Consider one stream, keeping only the rows that use it, and first
construct the forward counters. Put $K=L^2$ and $\lambda=1/(8KL)$.
At cut $j$, the forward counter at level $t$ is obtained from the
last $K_t$ events through $j$. For each of them we test whether
its position is at least the start of the row. We will round the
position in the order of the starts.

\paragraph{The code at a cut.}
Fix $q\in\{1,\ldots,K\}$. Let $v_t$ be the position of the $q$th
most recent event of level $t$ through $j$, using zero for an absent
event. Set
\[
  M_t(x)=\sum_{\substack{i:l_i\le x\\h_i\le t}}4^{h_i},
  \qquad D_t=M_t(j)-M_t(v_t),\qquad
  d_t=\floor{\log_2\max\{1,D_t\}} .
\]
The mass $M_t$ counts all starts in this stream up to level $t$,
including those of rows that have already ended.
Nesting implies $v_{t+1}\le v_t$. Since the set of starts used in
the mass only grows, $D_t$ is nondecreasing. All masses are at most
$4nm^2$. Thus the sequence of $d_t$ can be written in $O(\log(2nm))$
bits by recording the first exponent and successive increases
in unary, with a separator per level.

For a present event round $M_t(v_t)$ up to a multiple $R_t$ of
$a_t=\lambda 2^{d_t}$. Store the integer
\[
                  \floor{M_t(j)/a_t}-R_t/a_t .
\]
It lies between $-1$ and $2/\lambda$ since $D_t<2^{d_t+1}$.
The decoder knows $M_t(j)$ and recovers $R_t$. Use a separate
symbol for absence. For a row of level $t$ with $l_i\le j$ count
the event if it is present and $M_t(l_i)\le R_t$.
Sum the tests for $q\le K_t$ and set the proposed count to zero
at cut $l_i-1$. This gives a list by enumerating the codes, without
knowing the events. The description uses $O(K\log(2L)\log(2nm))$
bits per stream and direction. All tests are computable with
polynomially many bit operations.

\paragraph{Why a wrong count need not cost many failures.}
For a fixed stream use the codes just defined from its true events.
An event $v$ of level $t$ is retained from its arrival until the
last cut $u_v$ before the $K_t$th subsequent event, or through
the final cut if there are fewer. During that time its rank $q$
may change. For this event the difference $M_t(j)-M_t(v)$ increases
weakly with $j$. The grid step can grow only by powers of two, so the
rounded threshold never decreases. All true incidences are counted.
A row starting after $v$ can count it erroneously only if its start
lies in the extra mass admitted by the final rounded threshold.
This mass is at most
$\lambda(M_t(u_v)-M_t(v))$ when the difference is positive.
When it is zero there is no such start. A start of level $t$
has mass $4^t$ and price $2^t$. Thus the total price of rows that
ever count $v$ erroneously is at most
\begin{equation}\label{eq:mass}
                \lambda 2^{-t}\bigl(M_t(u_v)-M_t(v)\bigr).
\end{equation}

For a fixed row the proposed count is the correct capped count
plus the number of these extra events. If their set stays unchanged
and empty, the forward update passes. If it stays unchanged and
nonempty, the new true count is below the cap, and both counts
increase by the same event indicator. Again the update passes.
Each extra event can enter the set once and leave it once, by
monotonicity during its lifetime. Hence we pay for at most two
failures per erroneous incidence.

At any one level at most $K$ event lifetimes cover a given start.
Summing twice~\eqref{eq:mass} bounds the price of forward failures by
\[
    2\lambda K\sum_i4^{h_i}\sum_{t\ge h_i}2^{-t}
               =4\lambda K\sum_i H_i .
\]
Reflect the selected events by $j\mapsto m+1-j$ and each interval
by $[l_i,r_i]\mapsto[m+1-r_i,m+1-l_i]$. The forward count at
reflected cut $m-j$ is the backward count at cut $j$, with the
same bound on failures. Taking the product of the lists in both directions
costs at most $\sum_i H_i/L$ in failures for this stream.
Finally take the product over the four streams, with a single empty
entry for a stream without queries. Each row participates in two
streams, proving~\eqref{eq:fail} and the stated bit bound.
\end{proof}

\end{document}